\documentclass{llncs}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Two-Mask Reduction to Oblivious Transfer — Computationally Private Inner Products at the Square-Root Error Scale},pdfauthor={Zhaoqian Liu and Renwen Ma}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\xor}{\oplus}

\newcommand{\sgn}{\operatorname{sgn}}
\begin{document}
\title{A Two-Mask Reduction to Oblivious Transfer}
\subtitle{Computationally Private Inner Products\\at the Square-Root Error Scale}
\author{Zhaoqian Liu\thanks{\href{mailto:zhaoqianliu@link.cuhk.edu.cn}{\email{zhaoqianliu@link.cuhk.edu.cn}}} \and Renwen Ma}
\institute{}
\maketitle
\renewcommand{\abstractname}{Abstract\textemdash}
\begin{abstract}
How accurate must a two-party inner-product protocol be for computational
differential privacy to imply oblivious transfer (OT)? Haitner et al.\ (CRYPTO
2025) showed that error of order $n^{1/6}$ suffices.
\href{https://hexagonmath.org/2612.06381v2}{Liu et al.}\ raised
the tolerated error to order $n^{1/4}$ via an approximate weak erasure
channel (AWEC). For fixed privacy parameter $\varepsilon>0$, their
matching conditional lower bound shows that $1/4$ is optimal for a
class of universal one-call AWEC reductions in which the sender
outputs a partial inner product.

To exceed this exponent, our two-mask reduction extracts a pair of
bits from each accepted trial. The receiver's private choice emerges
from the pattern of disagreements across four such trials. We obtain
OT at error $c\sqrt n$ for a sufficiently small constant $c$. We
require computational privacy of both complete views against nonuniform
circuits, a fixed privacy multiplier, additive slack $O(1/\sqrt n)$
and success probability at least $0.999$ on independent uniform sign
inputs. Only one party needs the estimate.

The parties exchange independently masked vectors. The linear noise
terms cancel when we subtract the local estimates, leaving the source
error plus a sum of products of mask errors. A Gaussian comparison
bounds how well efficient tests of either party's view can distinguish
agreement from disagreement after disclosure and rounding. Parity
checks let the receiver identify the more reliable of two pairs of
trials. The bound gives enough privacy to amplify the resulting weak
OT to chosen-input bit OT with static semi-honest security. We give a
Lean~4 proof in a finite experiment with encoded local views.
\end{abstract}

\section{Introduction}\label{sec:intro}
For independent uniform $X,Y\in\{-1,1\}^n$, the inner product
$T=\ip XY$ has standard deviation $\sqrt n$. An observer who always
answers zero already achieves this scale of error without communication.
Changing one sign changes $T$ by two. A trusted curator can therefore
release $T$ with constant error at fixed $\varepsilon>0$ and fixed
confidence by adding Laplace noise~\cite{dmns}. Given oblivious
transfer (OT), the parties can achieve this accuracy by secure
computation~\cite{gmw,vadhan}. How accurate must a computationally
private inner-product protocol be to imply OT in turn?

The distinction between a public transcript and a party's view is
central to this question. An external observer lacks both inputs.
Each party knows its own input, coins and intermediate
values. McGregor et al.~\cite{mcg} established a separation between
central and two-party information-theoretic privacy.
Haitner, Mazor, Silbak and Tsfadia~\cite{hmst} showed that a nontrivial
estimate visible in the transcript implies key agreement, even under
privacy against an external observer. Their result reaches the
square-root scale and allows low success probability. OT also requires
the parties to protect their secrets from one another. Alice holds
bits $x_0,x_1$ and Bob holds a choice bit $c$. Bob obtains $x_c$,
Alice learns nothing about $c$
and Bob learns nothing more about $x_{1-c}$~\cite{egl}.
This form of OT suffices for general secure computation~\cite{kilian}.

Haitner, Mazor, Silbak, Tsfadia and Yan (HMSTY)~\cite[Theorem 5.3]{hmsty}
obtained OT for error at most $c_2 e^{-c_1\varepsilon}n^{1/6}$, success
probability $0.999$ and $\delta\le 1/(3n)$. They asked whether the
implication reaches the square-root scale~\cite[Sect.~1.2]{hmsty}.
Liu et al.~\cite[Thm.~1 and p.~6]{lmquarter} raised the tolerated
error to order $n^{1/4}$ for fixed $\varepsilon$. Both reductions
construct an approximate weak erasure channel (AWEC). Bob must hide
whether he changed his reply to erase a partial inner product.
For fixed $\varepsilon>0$, the matching conditional lower
bound~\cite[Thm.~5]{lmquarter} rules out a larger exponent for the
class of universal one-call AWEC reductions in Sect.~\ref{sec:overview},
even if Bob chooses the changes adaptively.

Can we obtain OT without asking Bob to erase a partial inner product?
Our two-mask reduction tolerates error $c\sqrt n$ for a sufficiently
small constant $c$ under the nonuniform privacy and high-confidence
accuracy assumptions of Theorem~\ref{thm}. Only Bob needs the estimate.
On every trial, Alice and Bob exchange independently masked copies
of their full inputs. The linear noise terms cancel in the difference
of their local estimates. The remaining mask noise is a sum of $n$
products, one per coordinate. Its standard deviation is proportional
to $\sqrt n$. Each accepted trial yields one bit per party. Bob's private
random choice arises later, from parity checks on four such trials.

\subsection{Result and security model}
Write $\kappa$ for the security parameter and $y^{(i)}$ for $y$
with coordinate $i$ negated. We use the indistinguishability formulation
of computational differential privacy (CDP)~\cite{cdp} with multiplier
$\lambda=e^\varepsilon$. A complete view contains the party's input, consumed random bits,
all messages it observes, and its output. Independent unused tape
padding can be fixed and averaged identically in both experiments. Local states
computed from these data may be retained. Parties run in strict
probabilistic polynomial time with independent fair coins. All strings
have polynomial-length encodings, padded where needed.

\begin{theorem}\label{thm}
Let $n=n(\kappa)$ be a positive polynomial-time computable integer
tending to infinity and bounded by a polynomial. Suppose a two-party
protocol without external setup can be run locally and invoked afresh
with independent tapes and no shared state between calls. Write
$W_A,W_B$ for its complete views. Bob can read a polynomial-bit rational
estimate $O$ from $W_B$ in polynomial time.

Fix $\lambda\ge1$ and a public integer $\Lambda\ge\lambda$.
Suppose that for every nonuniform polynomial-size Boolean circuit
family $D$, for all sufficiently large $\kappa$ and all $x,y,i$,
\begin{align*}
 \Prb[D(W_A(x,y))=1]&\le
 \lambda\Prb[D(W_A(x,y^{(i)}))=1]+\delta,\\
 \Prb[D(W_B(x,y))=1]&\le
 \lambda\Prb[D(W_B(x^{(i)},y))=1]+\delta .
\end{align*}
The same $\delta=\delta(\kappa)\ge0$ applies to all tests and inputs.
On independent uniform sign vectors $X,Y$, suppose eventually
\[
 \delta\sqrt n\le\Lambda,\qquad
 \Prb[|O-T|\le\ell]\ge 0.999,\qquad
 \ell\le 2^{-42}\sqrt n/\Lambda .
\]
Then there is a uniform protocol for fixed $\Lambda$ realizing
one-out-of-two bit OT against one static semi-honest corruption.
For every input triple the receiver's error is eventually at most
$2^{-\kappa}$. For either party, a polynomial-time simulator given
only its input and ideal output produces a view which, jointly with
the ideal answer, is computationally indistinguishable from the real
view and answer against nonuniform polynomial-size circuits.
\end{theorem}

All calls use the same $\kappa$. The reduction draws fresh independent
uniform $X,Y$ itself. Bob can clamp $O$ to $[-n,n]$ since $|T|\le n$.
The accuracy assumption is an average over these inputs and source
tapes. Privacy is pointwise in the inputs. The theorem also applies
when CDP includes a test-dependent negligible additive term, after
increasing the fixed budget to absorb that term and imposing the
corresponding accuracy condition. Indeed $n$ is polynomially bounded.

\paragraph{Range of the result.}
At fixed $\lambda$ and $\delta=O(n^{-1/2})$ some constant $\Lambda$
works for every $\ell=o(\sqrt n)$, eventually. For the no-message
estimate $O=0$, Hoeffding's inequality~\cite{hoeffding} gives
$\Prb[|T|>4\sqrt n]\le 2e^{-8}<0.001$. Its views satisfy perfect privacy.
Consequently a statement covering every constant times $\sqrt n$ would
already imply OT in the plain model without an informative source.
This explains the exponent. The optimal constant remains open.

\begin{table}[htb]
\caption{Implications for fixed privacy multiplier. Error entries give
scales up to sufficiently small constants. The first row specializes a
success--error tradeoff to constant success.}\label{tab:prior}
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Result & Estimate & Error scale & Consequence\\
\midrule
HMST~\cite[Thm.~1.3]{hmst} & Public & $\sqrt n$ & Key agreement\\
HMSTY~\cite[Thm.~5.3]{hmsty} & One party & $n^{1/6}$ & Semi-honest OT\\
Liu et al.~\cite{lmquarter} & One party & $n^{1/4}$ & Semi-honest OT\\
\textbf{This work} (Thm.~\ref{thm}) & One party & $\sqrt n$ & Semi-honest OT\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Comparison of assumptions.}
Table~\ref{tab:prior} isolates the error exponent. HMST allow transcript
privacy and in particular give an extension for $\delta\le n^{-2}$.
HMSTY allow a growing $\varepsilon$ in their stated range and give a
uniform black-box reduction. Our protocol and simulators are uniform.
Both the fourth-root result and Theorem~\ref{thm} require nonuniform
CDP for the two complete views.

For a direct comparison, take a source as in Theorem~\ref{thm} with
fixed $\varepsilon$, $\delta\le 1/(3n)$ and success at least $0.999$.
Set $\xi=e^{-\varepsilon}/3$ in~\cite[Thm.~1]{lmquarter} and
$\Lambda=\lceil e^\varepsilon\rceil$ here. The sufficient error radius
grows by a factor $\Theta_\varepsilon(n^{1/4})$ over the fourth-root
result and $\Theta_\varepsilon(n^{1/3})$ over HMSTY. Theorem~\ref{thm}
also permits additive slack of order $1/\sqrt n$.

\subsection{Technical overview}\label{sec:overview}
\paragraph{Where the fourth root comes from.}
In the AWEC of HMSTY~\cite[Sect.~6]{hmsty}, Alice reveals her signs
outside a random set $H$. Bob returns his signs on $H$, refreshing
some of them on erasure. Alice outputs the partial inner product
with his reply. At fixed $\varepsilon$, HMSTY set the number of
refresh draws $k$ proportional to $\ell^2$ to erase at radius $\ell$.
Their hiding argument requires $k\le c_\varepsilon n^{1/3}$, which
gives the exponent $1/6$. Liu et al.~\cite[Sect.~2.2]{lmquarter}
sum the signed effects of the draws before applying an orthogonality
bound. This lets Bob hide $k=\Theta_\varepsilon(\sqrt n)$ draws.
Since the radius scales as $\sqrt k$, this yields an error of order
$n^{1/4}$.

Could Bob improve the exponent by choosing which signs to change?
For fixed $\varepsilon>0$, the converse in~\cite[Thm.~5]{lmquarter}
bounds the radius by $O_\varepsilon(n^{1/4})$ under its implementation
hypothesis, even for adaptive rewrites. It applies to universal one-call
AWEC constructions in which $H$ is independent of the execution,
Bob returns $Y_H$ on delivery, and Alice outputs the partial inner
product described above.

\paragraph{Why two masks?}
Each party masks its full input independently on every trial. Let
$P,Q$ be the rescaled messages, unbiased for $X,Y$, respectively.
Alice computes $A=\ip XQ$ and Bob computes $B=O-\ip P{Y-Q}$.
The linear noise terms cancel in the difference
\[
     B-A=(O-T)+\ip{X-P}{Y-Q}.
\]
The interaction is a sum of $n$ independent, centered products of mask
errors. At a fixed flip probability its standard deviation is proportional
to $\sqrt n$, so $c\sqrt n$ is a small fraction of it for small enough $c$.

\paragraph{What a view can predict.}
The variance calculation precedes disclosure. Our Gaussian comparison
must account for both messages and the one factor each party knows.
Let $Z$ denote the interaction normalized to variance one.
For an efficient test $F$ of one view and an interval $I$ repeated
periodically, we bound
$\E[F(\one_{\{Z\in I\}}-\Prb[N\in I])]$ for standard normal $N$.
The amplifier tolerates the constant part of this error.
Both reductions use orthogonality to control coordinate scores.
In the fourth-root proof they measure the effect of a refresh.
Here they arise from a Stein expansion~\cite{stein}.
Keeping every coordinate lets us apply Bessel's inequality.
Deleting one coordinate allows a simultaneous flip of the opposite
input and mask that preserves the disclosure pointwise. CDP then
compares the rare flipped coordinate to the frequent unchanged one.
A clipped threshold bounds the cost of additive privacy slack.

\paragraph{How a private choice emerges.}
Rounding the local estimates into periodic windows gives, on acceptance,
bits with disagreement probability between $1/8$ and $0.15$. The Gaussian
comparison bounds each party's advantage in distinguishing agreement
from disagreement, even given its bit and full view.

Following Wullschleger~\cite{wec}, we group four independent accepted
trials into two pairs. Alice sends her parity for each pair. If exactly
one parity matches Bob's, its index gives Bob a random choice bit for
weak OT. Otherwise the parties retry. In the matching pair, an error
in the first bit requires two errors. In the other pair, the unique
error is equally likely to occur in either position. Changing its
position or changing which pair matches affects just two disagreement
bits. The same bound thus protects the unchosen bit and Bob's choice.

\paragraph{From prediction to simulation.}
We use Wullschleger's amplifier~\cite{wu} and convert random OT to
chosen-input bit OT (Sect.~\ref{sec:lift}). We replace one hidden
label at a time, preserving the tested party's view and the actual error.
The replacement proof uses a finite potential and works separately
for each party. It gives an explicit loss for all leaves combined.
Section~\ref{sec:formal} connects the protocol to the finite experiment
in Lean~4. Appendix~\ref{sec:fourier} gives a separate Fourier argument
for the particular windows used here.

\subsection{Related work}
\paragraph{From private computation to cryptography.}
Which assumptions are necessary to improve on information-theoretic
accuracy in distributed private computation~\cite{vadhan}?
For AND and XOR, a noticeable improvement implies one-way
functions~\cite{goyal13} and cannot be obtained from key agreement
by a fully black-box construction~\cite{kms}.
For XOR, different accuracy and privacy assumptions lead to
infinitely-often key agreement~\cite{hnoss} or to OT~\cite{goyal16,hmss}.
Encoding XOR in a single coordinate changes the inner product by
only two. At the error scale of Theorem~\ref{thm}, both possible answers
can lie in the same accuracy interval. We use fluctuations across all
coordinates.

\paragraph{From noisy bits to a private choice.}
Rabin's all-or-nothing transfer~\cite{rabin} and the one-out-of-two
form~\cite{egl} are equivalent~\cite{crepeau}. In the former,
only Bob knows whether he received the bit.
Cr\'epeau and Kilian~\cite{ck} obtained OT from a binary
symmetric channel. Later work gave efficient protocols for noisy
channels~\cite{c97,cmw} and studied how much leakage a weak OT
can tolerate~\cite{dks,wu}.

In a protocol, the error rate alone cannot control what the
parties learn from their views. Haitner et al.~\cite{hmss} study
log-ratio leakage between views conditioned on agreement and
disagreement. We bound the additive distinguishing gap for efficient
tests directly (Sect.~\ref{sec:window}) and track its loss through
the public parity checks (Sect.~\ref{sec:wot}).

\begin{table}[t]
\caption{Messages in one weak OT leaf. A slot retains the first trial
with a positive flag. A group uses four filled slots. The choice $C$
and the two syndromes stay with Bob.}\label{tab:messages}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Step & Alice to Bob & Bob to Alice\\
\midrule
Fresh source & \multicolumn{2}{c}{Run on $X,Y$ with estimate $O$ at Bob}\\
Disclosures & $U=X\odot R$ & $V=Y\odot S$\\
Phase & Shift $\theta$ & Window flag\\
Two pairs & Parities $h_0,h_1$ & Flag $[s_0\ne s_1]$\\
\midrule
Private outputs & $a_{01},a_{11}$ at Alice & $C,b_{C1}$ at Bob\\
\bottomrule
\end{tabular}
\end{table}

\section{A residual from two public messages}\label{sec:mask}
Table~\ref{tab:messages} gives the exchange up to weak OT.
Take $t=2^{-30-\lceil\log_2\Lambda\rceil}$.
A sign is flipped precisely when all $30+\lceil\log_2\Lambda\rceil$
fresh fair bits for that coordinate are zero. Then
\[
  2^{-31}/\Lambda<t\le 2^{-30}/\Lambda,\qquad
  r=1-2t,\quad \sigma=2\sqrt{t(1-t)}/r,\quad H=\sigma^2\sqrt n .
\]
We fix $t$ throughout. The bounds $\lambda\le\Lambda$ and
$\delta\sqrt n\le\Lambda$ give, eventually,
\[
 (1+\sqrt\lambda)\sqrt t\le 2^{-14},\qquad
 (1+\sqrt\lambda)t\le 2^{-29},\qquad t\sqrt n\,\delta\le 2^{-30}.
\]
In particular $t\le2^{-30}$ alone would not suffice for arbitrary
fixed privacy parameters.

After the source call Alice and Bob independently draw sign vectors $R,S$.
Every coordinate is negative with probability $t$, independently. Exchange
$U=X\odot R$ and $V=Y\odot S$, where $\odot$ denotes coordinatewise
multiplication. Each disclosure is a coordinatewise randomized
response~\cite{warner}. With $P=U/r$, $Q=V/r$, the parties compute
\[
          A=\ip XQ,\qquad B=O-\ip P{Y-Q}.
\]
Alice knows $A$ and Bob knows $B$. Direct expansion gives
\begin{align}
 B-A&=O-T+\ip{X-P}{Y-Q}=O-T+HZ, \label{eq:main}\\
 Z&=\frac1{\sqrt n}\sum_i X_iY_i\xi_i\eta_i,\qquad
 \xi_i=\frac{1-R_i/r}{\sigma},\quad \eta_i=\frac{1-S_i/r}{\sigma}.
 \label{eq:noise}
\end{align}
With $a=\sqrt{t/(1-t)}$, each of $\xi_i,\eta_i$ is $-a$ on an unchanged
sign and $1/a$ on a flipped sign. Conditional on the original inputs and
the entire original execution, these $2n$ variables are independent,
centered and of variance one. The conditioning here precedes disclosure.
In particular,
\[
       \ell/H\le 2^{-13}=:\gamma
       \qquad\text{since}\qquad \sigma^2\ge 4t .
\]
The noise scale is proportional to $\sqrt n$ at fixed $t$. Our use of
linearity is to cancel both terms that involve only one party's masking error.

Let $J_A$ contain Alice's entire view through this exchange, including
$X,W_A$, the coins for $R$, and $V$. Define $J_B$ symmetrically, including
$Y,W_B,O$, the coins for $S$, and $U$. Computed quantities are implicit.
We use a normal comparison against one of these views at a time. Conditioning
on both of them would determine $Z$.

\section{A Gaussian comparison for either complete view}\label{sec:stein}
Let $N$ be standard normal. Fix a period $L>0$. A periodic interval is
an interval of length at most $L$ repeated modulo $L$. Endpoints may vary
with the security parameter.
\begin{lemma}[Weighted normal comparison]\label{lem:normal}
For $J=J_A$ or $J_B$, every nonuniform polynomial-size test with polynomial-bit output
$F(J)\in[0,1]$ and every periodic interval $I$ of period $L$ satisfy
\[
 \left|\E F(J)\big(\one_{\{Z\in I\}}-\Prb[N\in I]\big)\right|
 \le \underbrace{1.3(1+\sqrt\lambda)\sqrt{t}
                  +2.6t\sqrt n\,\delta}_{\displaystyle b_n}
      +o(1).
\]
The remainder is uniform over intervals fixed independently of this
execution and over circuits of each fixed polynomial size bound.
For fixed $t,L,\lambda$ it can be taken to be $O_{t,L,\lambda}(n^{-1/4})$
once the requisite CDP tests are covered. This does not specify their
onset in $\kappa$. The conclusion holds with $-Z$ as well.
\end{lemma}

\begin{proof}
We first use a Lipschitz function $h:\mathbb R\to[0,1]$ of finite Lipschitz
bound. The normal Stein equation and its solution~\cite{chen} are
\[
 f'(z)-zf(z)=h(z)-\E h(N),\qquad
 f(z)=e^{z^2/2}\int_{-\infty}^z (h(u)-\E h(N))e^{-u^2/2}\,du .
\]
Use the shorter normal tail on each side of zero. It yields
$\|f\|_\infty\le\sqrt{\pi/2}<1.26$, $|zf(z)|\le1$, and thus
$\|f'\|_\infty\le2$. Write $b_i=X_iY_i\xi_i\eta_i/\sqrt n$,
$Z_i=Z-b_i$, and $M=\sum_i b_i^2$. Conditional on the original execution,
$b_i$ and $Z_i$ are independent, $\E|Z_i|\le1$,
$|b_i|\le 1/(t\sqrt n)$ and $\E b_i^2=1/n$. Consequently,
\[
 \E|M-1|\le (\textstyle\sum_i\E b_i^4)^{1/2}\le 1/(t\sqrt n),
 \qquad \sum_i\E|b_i|^3\le 1/(t\sqrt n).
\]
From the Stein equation,
$|f'(z+u)-f'(z)|\le(1.26+2|z|+\operatorname{Lip}(h))|u|$.
Let $D_0=1/(t\sqrt n)\le1$ eventually. Pointwise write
$b_i(f(Z)-f(Z_i))=b_i^2f'(Z)+r_i$. The derivative bound just proved gives
\[
 |r_i|\le\tfrac12(1.26+2|Z_i|+2D_0+\operatorname{Lip}(h))|b_i|^3.
\]
Use conditional independence of $Z_i$ and $b_i$ only after bounding
$|F|\le1$. Substituting $Z=\sum_i b_i$ in the Stein equation leaves
$(1-M)f'(Z)-\sum_i b_i f(Z_i)-\sum_i r_i$.
Since $\E|(1-M)f'(Z)|\le2D_0$, we have
\begin{equation}\label{eq:taylor}
 \left|\E F(J)(h(Z)-\E h(N))\right|
 \le\left|\sum_i\E b_i F(J) f(Z_i)\right|
             +(5+\operatorname{Lip}(h)/2)D_0 .
\end{equation}
There is no independence assumption on $F(J)$ in this calculation.

\paragraph{A common score for the frequent signs.}
Take Alice's side. Fix $X,Y,W_A,S$ and test coins, and average over all of
Alice's fresh mask coins, including any extra bits used to sample $R$.
Define
\[
 u_i=\E_R[\xi_i F(J_A)f(Z_i)],\qquad
 v_i=\E_R[\xi_i F(J_A)f(Z)] .
\]
The $\xi_i$ are orthonormal over these coins. Bessel's inequality for
the single function $F(J_A)f(Z)$ gives $\sum_i v_i^2\le1.26^2$.
When $S_i=+1$, the Lipschitz bound on $f$ gives
$|u_i-v_i|\le 2a/\sqrt n$ since $\E_R\xi_i^2=1$.
Always $|u_i|\le1.26\E|\xi_i|\le 2.6\sqrt t$.

Let $\E_+$ and $\E_-$ average over a uniform index $i$ and the fixed
variables above, conditioned on $S_i=+1$ and $S_i=-1$, respectively. Then
\begin{equation}\label{eq:bessel}
 (\E_+u_i^2)^{1/2}\le
 \frac{1.26/\sqrt{1-t}+2a}{\sqrt n}\le\frac{1.3}{\sqrt n}.
\end{equation}
The factor $1/\sqrt{1-t}$ permits conditioning on a frequent sign even
though $v_i$ depends on $S_i$.

\paragraph{A neighboring input for the rare signs.}
Fix $x,y,i,S$ with $S_i=-1$. Compare to $y'=y^{(i)}$, $S'=S^{(i)}$.
Both experiments supply the same $V=y\odot S=y'\odot S'$. Write $w_A$
for an arbitrary candidate source view. For each local mask tape the
reconstructed $J_A$ is the same function of $w_A$ in the two experiments,
and $Z_i$ omits the changed coordinate. Thus the functions
$u_i(w_A;x,y,S)$ and $u_i(w_A;x,y',S')$ agree pointwise.
The corresponding identity would not follow for $v_i$.
Only the probability law of $w_A$ changes. Compare those laws by CDP
before averaging over the fixed parameters. The map sends the rare
experiment to the frequent one because $Y$ is uniform and independent
of $S$. For $s>0$, applying this argument to $(|u_i|-s)_+$ gives
\begin{align*}
 \E_-|u_i| &\le s+\lambda\E_+(|u_i|-s)_+
+2.6\sqrt t\,\delta+O_\lambda(n^{-2})\\
 &\le s+\frac{1.3^2\lambda}{4ns}
+2.6\sqrt t\,\delta+O_\lambda(n^{-2}).
\end{align*}
Here $(x-s)_+\le x^2/(4s)$ for $x\ge0$. Choose
$s=1.3\sqrt\lambda/(2\sqrt n)$.

\paragraph{Computational justification.}
For every fixed polynomial size bound, CDP eventually holds simultaneously
for all Boolean circuits of that size and all fixed input pairs. Otherwise
select a violating circuit and pair on each bad parameter to obtain a
violating nonuniform family. Hardwire $x,y,i,S$ and test coins, keeping
the candidate view as the circuit input. In particular the advice is
independent of the realized source tape.

Each summand defining $Z_i$ before the factor $1/\sqrt n$ lies in
$\{\pm a^2,\pm1,\pm a^{-2}\}$, so only polynomially many count tuples
are possible. Store rounded $f$ values indexed by these tuples in a
nonuniform table. Individual samples for $u_i$ are bounded by
$1.26/\sqrt t$. Using $O_t(n^4)$ independent local mask tapes gives
expected absolute error at most $n^{-2}$ after a suitable choice of
constant, uniformly for every candidate view. Round the table,
threshold and coin probabilities to sufficient precision to add at
most another $n^{-2}$ in the original score. Absolute value, positive
part, and clipping are 1-Lipschitz. Convert the clipped score into an
acceptance probability by dividing by $2.6\sqrt t$. CDP applies by
fixing and then averaging these auxiliary random tapes. The additive
cost in the original units is $2.6\sqrt t\,\delta+O_\lambda(n^{-2})$.
The size bound is uniform over the values of the advice, including the
entries of the table. The table is never needed by the protocol.

Finally $(1-t)a=t/a=\sqrt{t(1-t)}$, so the first term of
\eqref{eq:taylor} is at most
\[
 \sqrt{nt(1-t)}\,(\E_+|u_i|+\E_-|u_i|)
\le b_n+O_{\lambda}(n^{-3/2}).
\]
For Bob the score is $u_i^B=\E_S[\eta_i F(J_B) f(Z_i)]$ at fixed
$X,Y,W_B,R$. On a rare $R_i$ use
$(X,R)\mapsto (X^{(i)},R^{(i)})$. It keeps $U$ unchanged.
The estimate $O$ is read from the candidate $W_B$. It is never
conditioned upon in the neighboring-input experiment.

\paragraph{Smoothing the interval.}
For a periodic interval $I$, use lower and upper ramps of width
$\rho=n^{-1/4}$. They are $\min(1,\operatorname{dist}(z,I^c)/\rho)$
and $\max(0,1-\operatorname{dist}(z,I)/\rho)$, respectively, with
the trivial constant choices for an empty or full set. Both have
Lipschitz constant at most $1/\rho$.
Their difference is supported within $\rho$ of the two endpoints.
If $G_L$ bounds the folded normal density, the Gaussian mass there is
at most $4G_L\rho$. The test is nonnegative. Sandwiching the indicator
therefore adds at most
\[
  4G_L\rho+(5+1/(2\rho))/(t\sqrt n)+O_\lambda(n^{-3/2})
\]
to $b_n$. The preceding finite-size argument works for changing ramps
because its only dependence on their Lipschitz bound is explicit.
Reflection gives the assertion for $-Z$.
\qed\end{proof}

\section{Producing two bits with a hidden disagreement}\label{sec:window}
Set $P_0=9/4$, $L=2P_0$, $w=1/8$ and use grid spacing
$\Delta=2^{-\kappa-2}$. Let $A',B'$ be $A/H,B/H$ rounded to the nearest
grid point, breaking ties towards the smaller value. Each input to the
rounding operation is a polynomial-bit rational divided by $\sqrt n$.
A binary search on the grid needs only polynomially many comparisons.
Compare signs first, then square nonnegative magnitudes and compare
rationals exactly. Use the half-open window $[-w,w)$.

\begin{enumerate}
\item Alice chooses a fair bit $L_A$ and a uniform grid point
$u\in[-w,w)$. She sends $\theta=(L_A P_0+u-A')\bmod L$.
\item Bob computes $(\theta+B')\bmod L$. If it lies within the window
around $L_B P_0$ modulo $L$ for $L_B\in\{0,1\}$, he sends an acceptance
flag and keeps $L_B$. Otherwise he sends a rejection flag. After rejection
both discard this trial and start with a fresh source invocation.
\end{enumerate}

The accepted bits have disagreement $D=L_A\xor L_B$. We need that the
complete view of either party gives little information about $D$,
including local randomness and the messages. The following argument
applies to a single accepted trial. Rejected histories are handled below.

\paragraph{Symmetric analysis.} Equivalently, draw $\theta$ uniformly on
the whole grid modulo $L$ and condition on Alice passing her window.
For each fixed pre-phase execution the passing probability is $2w/P_0$,
and the two descriptions agree exactly. In the symmetric experiment
condition first on the tested party passing. Its own bit and offset $u$
are uniform independently of all preceding variables. Its view,
including $\theta$, can be reconstructed from $J$, its bit and $u$,
and the acceptance flag set to true. For every fixed pre-phase
execution and every local bit and offset, exactly one value of $\theta$
realizes them, with probability $\Delta/L$. Alice's $\kappa+1$ sampling
bits are recoverable from her bit and offset. For Bob the hypothetical
condition that Alice passes supplies no extra message. Fixing the local
bit and offset therefore produces an efficient $F(J)$ and an interval
independent of $J$. Normalize only after averaging over these fixed
parameters and enforcing the other window. This order keeps the
pre-phase distribution unchanged when Lemma~\ref{lem:normal} is invoked.

\paragraph{Gaussian reference.} Write $\varphi$ for the standard normal
density. Define
\[
 g(x)=\sum_{m\in\mathbb Z}\varphi(x+mL),\qquad
 K_j(u)=\frac1{2w}\int_{-w}^w g(jP_0+v-u)\,dv
 \quad(j=0,1).
\]
For fixed local bit and offset, replacing the other phase displacement
by $N$ gives probability $2wK_j(u)$ of acceptance with $D=j$.
The Gaussian is symmetric, so this holds from either side.

\begin{lemma}[Window probabilities]\label{lem:win}
Condition on the local passing bit value and offset as above, and let
$G_j$ be the event that the other party passes with $D=j$. For any test
$0\le F\le1$ as above, eventually
\begin{equation}\label{eq:window}
 \left|\frac{\E[F(J)\one_{G_j}]}{2w}-K_j(u)\E F(J)\right|\le 0.001 .
\end{equation}
\end{lemma}
\begin{proof}
The Fourier series of the folded density, obtained by integrating the
normal characteristic function over the translates, is
\[
 g(x)=\frac1L\left(1+2\sum_{m\ge1}e^{-(m\omega)^2/2}\cos(m\omega x)\right),
 \qquad \omega=2\pi/L.
\]
It gives $\|g\|_\infty<0.4$, $\|g''\|_\infty<0.4$,
$0.3989<g(0)<0.3991$, $0.0634<g(P_0)<0.0636$.
For example, use the first four harmonics and bound the tails for $m\ge5$
by geometric series with ratio $10^{-4}$, also after two derivatives.

The actual displacement from the local phase to the other phase is
\[
     \pm Z\ \pm (O-T)/H+e,\qquad |e|\le\Delta ,
\]
where both signs are positive for Alice and negative for Bob. First
substitute $\pm Z$ alone in the other party's acceptance test, leaving
the tested view unchanged. To bound this substitution, condition on the
original inputs and source execution. The local offset and bit remain
independent of that execution and of the mask coins in the symmetric
analysis. Uniformly for these fixed inputs, $Z$ has periodic-interval
probabilities within $o(1)$ of the normal ones. Indeed, the ordinary
Berry--Esseen bound for independent summands~\cite{berry,esseen} is $O(1/(t\sqrt n))$ by the third-moment
estimate above. Truncate at a fixed large radius, sum the errors over
the finitely many intersecting intervals, and then send the radius to
infinity using the unit variance. This comparison is unconditional in
the fresh masks. Its error is uniform over original executions,
translations and interval lengths up to $L$, since neither the
third-moment bound nor the number of intervals intersecting the
truncation region depends on those choices.

On a successful source call the shift $(O-T)/H$ is fixed and has
magnitude at most $\gamma$. Each of the two one-sided set differences
between the original and shifted windows lies in at most two boundary
strips. For the fixed signed shift $c=\pm(O-T)/H$, their total length
per period is at most $(c+\Delta)_++(\Delta-c)_+\le |c|+2\Delta$,
allowing the rounding error to depend on the masks.
Since $F$ lies in $[0,1]$, the absolute difference of weighted probabilities
is bounded by the larger of the two one-sided probabilities. This costs
at most $0.4\gamma+o(1)$. On a failed call, any translation has probability
at most $0.4(2w+2\Delta)+o(1)$ and the same bound holds for the reference
window. The difference of the two nonnegative weighted quantities
satisfies that same bound. The source failure probability before
conditioning on the other party is at most $0.001$.

Apply Lemma~\ref{lem:normal} to the remaining reference window. Altogether,
the normalized loss in \eqref{eq:window} is at most
\begin{multline*}
 \frac{b_n}{2w}+\frac{0.4\gamma}{2w}+0.4\cdot0.001+o(1)\\
 \le\frac{2.6\cdot2^{-15}+2.6\cdot2^{-30}}{0.25}
        +\frac{0.4\cdot2^{-13}}{0.25}+0.0004+o(1)<0.001
\end{multline*}
eventually. This argument keeps the actual source estimate inside Bob's
view throughout. No DP comparison conditions on the source succeeding.
\qed\end{proof}

\paragraph{From weighted tests to conditional views.}
By symmetry $g'(0)=g'(P_0)=0$. Taylor's inequality gives
\[
 |K_j(u)-g(jP_0)|\le 0.2(u^2+w^2/3)\le 0.004167 .
\]
Hence $K_0\in[0.394,0.400]$, $K_1\in[0.059,0.068]$.
The folded density is symmetric around both centers, so $K_j$ is even.
Since $K_j'(0)=0$ and $\|K_j''\|_\infty\le 0.4$, for $0\le x\le y\le w$,
\[
  |K_j(y)-K_j(x)|\le\int_x^y 0.4v\,dv
    =0.2(y^2-x^2)\le 0.2w^2=0.003125.
\]
Replace any two arguments by their ordered absolute values. This bounds
the full range without requiring a sign for the second derivative.
Write $m_0=0.394$, $m_1=0.059$.

In the experiment conditioned on the tested party passing, let $M$ denote
the law of its reconstructed view with a forced positive flag, before
conditioning on the other party. Let $M_j$ be $M$ reweighted by
$K_j(u)/\E_M K_j(u)$. Its statistical distance to $M$ is at most
$0.003125/(4m_j)$ since the mean absolute deviation of a variable in an
interval is at most half its length. Let $Q_j$ denote the actual local
view given both pass and $D=j$. Averaging \eqref{eq:window} over the
local bit and offset yields for every efficient Boolean test $F$
\[
 |\E_{Q_j} F-\E_{M_j} F|\le 0.001/(m_j-0.001).
\]
Indeed, if $z=\E_{M_j}F$, apply the signed discrepancy in
\eqref{eq:window} to $F-z=(1-z)F-z(1-F)$ by linearity and then divide
by the actual normalized mass. Thus the efficient distinguishing gap
between $Q_0$ and $Q_1$, for either party, is at most
\begin{equation}\label{eq:eta}
 \eta=\sum_{j=0}^1\left(\frac{0.001}{m_j-0.001}+
                 \frac{0.003125}{4m_j}\right)<0.0351 .
\end{equation}
Thus, for a fixed efficient test of one party's view, the probability
of outputting one changes by less than $3.51$ percentage points
between agreement and disagreement. Each privacy comparison in
Sect.~\ref{sec:wot} changes the disagreement bits of two trials,
so it costs at most $2\eta$ before accounting for retry limits.
The reference measures used to prove the bound need no efficient
joint sampler.

\section{Four samples give weak OT}\label{sec:wot}
We combine two steps of Wullschleger~\cite[Sects.~4.2 and~3.2]{wec}.
A parity mismatch acts as an erasure, and Bob keeps a group when
exactly one pair is erased. The parity check implements the
repetition test of Cr\'epeau~\cite[Sect.~4.1]{c97} on random bits.
We track the full history of the source calls through both steps.

Each actual phase trial accepts with probability at least
$2w(0.393+0.058)=0.11275$. Given acceptance let $e=\Prb[D=1]$.
Equation~\eqref{eq:window} with the constant test implies
\[
      \tfrac18<\frac{0.058}{0.401+0.058}\le e
      \le\frac{0.069}{0.393+0.069}<0.15 .
\]
Obtain four independent accepted samples arranged in pairs $j=0,1$.
Let the two local bits in pair $j$ be $a_{j1},a_{j2}$ for Alice and
$b_{j1},b_{j2}$ for Bob. Write $D_{jk}=a_{jk}\xor b_{jk}$.

\begin{enumerate}
\item Alice sends both parities $h_j=a_{j1}\xor a_{j2}$. Bob computes
$s_j=h_j\xor b_{j1}\xor b_{j2}=D_{j1}\xor D_{j2}$.
\item Bob announces only whether $s_0\ne s_1$. Otherwise both restart
with four new samples. On acceptance Bob sets $C$ to the index with
$s_C=0$.
\item Alice outputs $X_0^*=a_{01},X_1^*=a_{11}$. Bob outputs $C$ and
$Y^*=b_{C1}$. Write $E=X_C^*\xor Y^*$.
\end{enumerate}

\paragraph{Correctness.} The even pair has errors $(E,E)$ and the odd pair
has errors $(R_*,1-R_*)$. Given acceptance, $C,R_*$ are independent
fair bits independent of $E$. These claims follow from the four
independent Bernoulli errors. In particular
\[
 \Prb[E=1]=\frac{e^2}{(1-e)^2+e^2}
 \le\frac{0.069^2}{0.393^2+0.069^2}<0.030 .
\]
\paragraph{Choice privacy with $E$ revealed.} Fix $E$ and couple $R_*$
identically for the two choices of $C$. Interchanging which pair is
even changes exactly two individual error bits. Given a fixed error
pattern, the four trial views are independent with the corresponding
laws $Q_0,Q_1$. Alice's extra messages are functions of her local bits
and the final flag is fixed. A two-coordinate hybrid using
\eqref{eq:eta} bounds the distinguishing gap by $2\eta$. The unused
coordinates can be fixed as nonuniform advice in each hybrid.

\paragraph{Unchosen-bit privacy with $E$ revealed.} Fix $C,E$. Distinguishing
the two values of $R_*$ changes only the two errors of the odd pair.
Bob can reconstruct both public parities from his bits and $s_0,s_1$,
which are determined by $C$. A predictor for $X_{1-C}^*$ predicts $R_*$
by XOR with $b_{1-C,1}$. The same hybrid bounds twice its success
probability minus one by $2\eta$.

\paragraph{Retries and running time.} Rejected histories are independent
of the accepted sample, by independence of attempts and the geometric
stopping rule at each level. The odd-pair probability $o=2e(1-e)$ lies
between $0.21875$ and $0.255$, so the final acceptance probability
$2o(1-o)>0.34$. The expected number of source calls before amplification
is below $4/(0.11275\cdot 0.34)<105$ for all sufficiently large parameters.
For strict polynomial time cap each of the four inner loops in each
of $\kappa$ outer attempts at $\kappa$ trials. On reaching either cap
without success, finish this weak OT leaf with two fresh independent
fair output bits per party. Continue the amplifier with this result.
The parties retain the full history, including partially filled groups. Coupling to the uncapped protocol, the
chance of a different outcome is at most
\[
     4\kappa(0.88725)^\kappa+(0.66)^\kappa.
\]
On ordinary completion, the event of finishing within the caps depends
only on the rejection histories and counts, which are independent of the
final retained samples. Histories within these caps have polynomial
length and may be fixed in the hybrids. For $\kappa\ge128$ the displayed bound is less than $0.001$
(the first term decreases since $(129/128)\cdot0.88725<1$).
On exhaustion each prediction advantage is at most one, even with
the entire log. The probability of exhaustion can therefore be charged
once to each advantage and to the error.

The resulting weak OT satisfies the following eventual version
of the bounds in~\cite[Definition~6]{wu}.
\[
    (p,q,\epsilon_{\rm err})=(0.072,0.072,0.031),\qquad
    p+q+2\epsilon_{\rm err}=0.206<0.24 .
\]
Here $p$ bounds Alice's prediction advantage for $C$ and $q$ bounds
Bob's for $X^*_{1-C}$, even with $E$ given. Advantage means twice
success probability minus one. We only require these inequalities
eventually. No branch in the protocol tests whether they hold.

\section{From weak to ordinary OT against circuits}\label{sec:lift}
We derive the statistical bounds of~\cite[Lemmas 3--4]{wu}
for each side directly. This allows the ideal distribution for a
computational reduction to depend on the party being protected.

\subsection{One-sided statistical formulation}
For a random weak sample write the sender outputs as $X_0^*,X_1^*$ and
the receiver outputs as $C,Y^*$. Include the error $E=X_C^*\xor Y^*$
in each tested view $Z_0$. The associated hidden label $H_0$ is $C$
for the sender and $X^*_{1-C}$ for the receiver, encoded as a sign.
The maximum statistical prediction advantage is
$\E|\E[H_0\mid Z_0]|$. Computational advantage is twice the
success probability of an efficient predictor minus one.

To send prescribed bits $x_0,x_1$ for a private choice $c$, the receiver
sends $d=c\xor C$. The sender replies with
$z_j=x_j\xor X^*_{j\xor d}$ for both $j$. The receiver gets
$z_c\xor Y^*=x_c\xor E$. In particular the error depends only on the
sample and is independent of the prescribed inputs. For fixed sender
inputs, the statistical distance between her two views for $c=0,1$
including $E$ equals the prediction advantage for $C$. The only new
incoming bit is $d$, whose two laws exchange the labels at each $Z_0$.
For fixed $c,x_c$, Bob's $z_c=x_c\xor Y^*\xor E$ is determined,
and $z_{1-c}=x_{1-c}\xor X^*_{1-C}$. The corresponding distance
for the two unchosen messages is exactly his prediction advantage.
These statements do not require the sample bits to be balanced.

\subsection{Composition of statistical channels} A binary channel with distributions $P_0,P_1$
has distance $\|P_0-P_1\|_1/2$. Repeating the same hidden input in
independent channels of distances $d_i$ gives distance at most
$1-\prod_i(1-d_i)$ by independent maximal couplings.
When a bit is split uniformly into two XOR shares, the difference of
the resulting laws is
$(P_0-P_1)\otimes(Q_0-Q_1)/2$, so the distance is $d_1d_2$.
Include each child's error in its channel output. These facts bound
the joint view without assuming any bound conditional on a specific
value of an error.

Let $p,q$ bound respectively Alice's and Bob's statistical advantage
and let $z\le1/2$ bound the error probability. For the privacy argument
only the tested side's bound is needed. At every level use fresh
independent child samples. Return to random OT by choosing the two
messages and the choice independently and uniformly at the new level.
For each party, the prediction advantage for its resulting hidden bit
is at most the corresponding channel distance, averaged over the other
independent prescribed inputs. For Bob the selected bit is recoverable
from his output and the error. Revealing all child errors also reveals
the parent error in the following constructions.

In these instructions every pair of bits is a private sender input to a
child transfer. Only the masked messages and masked choice specified
above are transmitted.
\begin{itemize}
\item For $R$, Alice chooses independent fair $u_0,u_1$ and uses pairs
$(u_0,u_1)$ and $(u_0\xor x_0,u_1\xor x_1)$ for the same choice $c$.
XOR the recovered bits. Alice sees repetition of $c$. Bob sees XOR
shares of the unchosen bit after fixing $u_c$, which is independent of
that bit.
\item For $S$, write $b=x_0\xor x_1$. Alice samples $t_0$ and Bob samples $c_1$,
independently and uniformly. Use pairs $(t_0,t_0\xor b)$ and
$(t_0\xor x_0,t_0\xor x_1)$ with choices $c_1$ and $c_1\xor c$.
XOR the recovered bits. Alice sees XOR shares of the choice.
For Bob, at fixed choices the two selected inputs are
$v=t_0\xor c_1 b$ and $v\xor x_c$. Here $v$ is uniform independently
of $x_{1-c}$, so we may fix it in the comparison. Each unselected
input equals its selected counterpart XOR $b$, hence Bob sees
repetition up to fixed relabelings.
\item For $E_3$, repeat both inputs three times, taking a majority at
the receiver. This repeats the hidden bit on either side.
\end{itemize}

The error for $R,S$ is the parity of two independent child errors,
and for $E_3$ it is their three-way majority. The resulting bounds are
\[
\begin{array}{c|ccc}
 &p'&q'&z'\\\hline
 R&2p-p^2&q^2&2z(1-z)\\
 S&p^2&2q-q^2&2z(1-z)\\
 E_3&1-(1-p)^3&1-(1-q)^3&3z^2-2z^3
\end{array}
\]
\paragraph{Schedule from the leaves to the root.}
Start from $(0.072,0.072,0.031)$. Apply $S$, then $E_3$, then $R$ to
independent copies at each level. This initialization runs once and yields bounds below
$(0.031,0.131,0.0206)$. Now repeat the sequence $R,S,E_3$.
One such sequence maps the parameters to at most
$(12p^2,6q^2,48z^2)$. Thus the new maximum of $12p,6q,48z$ is at most
the square of its previous value. It starts below $0.9888$. Take
$\lceil\log_2\kappa\rceil+6$ such sequences. As $0.9888^{64}<1/2$,
all three errors are at most $2^{-\kappa}$ for large parameters.
Each sequence uses $12$ child instances, hence the total number $N$
of leaves is $12^{7+\lceil\log_2\kappa\rceil}\le12^8\kappa^4$. These statistical bounds apply to each
side separately, before the computational reduction below.

\paragraph{Why the order matters.}
Consider an error-free random leaf where Bob also gets the unchosen bit
with independent probability $q$, and sees an erasure otherwise.
The leakage events combine by AND for $R$ and OR for $S,E_3$.
Indeed he needs both shares for $R$, while for $S$ either of the
two missing inputs gives $x_0\xor x_1$ when combined with the
corresponding selected input. In the complementary events the remaining
fair mask hides the unchosen bit. Thus initialization and one further
cycle act exactly by
\[
 W(q)=(1-(1-q)^6)^2,\qquad C(q)=1-(1-q^2)^6 .
\]
At $q=0.072$, both $C(W(q))$ and the first cycle of a schedule that
restarts initialization are about $0.098$. By the third cycle,
$C^3(W(q))<0.019$, whereas $(C\circ W)^3(q)>0.96$.
The first-cycle parameters alone cannot justify the iteration.

\subsection{Replacing the hidden bit at a fixed marginal}\label{sec:replace}
Impagliazzo's hard-core lemma~\cite{imp} locates a distribution
on which prediction is hard. Holenstein~\cite{hol} uses this principle
for weak bit agreement. Maurer and Tessaro~\cite{mt} and Applebaum,
Bitansky and Geier~\cite{abg} develop related methods for amplifying
indistinguishability.
Our interface needs the joint marginal of a complete local history
and the error to stay exactly fixed. This lets us run the statistical
argument without any efficient sampler for the replacement.

\begin{lemma}[One-sided replacement]\label{lem:replace}
Let $(V,H)$ be finite with $H\in\{-1,1\}$. Let $\mathcal D$ be a
class of Boolean tests on $(V,H)$ and $M$ a positive integer.
A score $s(v)$ sums at most $M^2+1$ terms of the form
$\pm(D(v,1)-D(v,-1))$ for $D\in\mathcal D$.
Allow repeated terms. For every such $s$, suppose each predictor
returning $\sgn s(V)$ when $|s(V)|>i$,
and a fixed sign otherwise, has correlation with $H$ at most
$r_0\in[0,1]$, for every integer $i\ge0$ and either fallback sign.
There exists a sign $H'$ jointly distributed with the same $V$ such that
$\E|\E[H'\mid V]|\le r_0$ and, for every $D\in\mathcal D$,
\[
       |\E D(V,H)-\E D(V,H')|\le 1/M .
\]
\end{lemma}
\begin{proof}
Write $h(v)=\E[H\mid V=v]$. For an integer threshold $k\ge0$ put
\[
 u_k(s)=(|s|-k)_+,\quad
 U_k(s)=\sum_{i=0}^{M-1}u_{k+i}(s),\quad
 a_k(s)=\sgn(s)\frac{u_k(s)-u_{k+M}(s)}M .
\]
Set $\sgn(0)=0$. Choose $0\le k\le M^2+1$ minimizing
$B_k(s)=\E U_k(s(V))+Mkr_0$. We abbreviate $s(V)$ by $s$.
The identity $U_k-U_{k+1}=M|a_k|$ and minimality give
$\E|a_k(s)|\le r_0$. At the last allowed threshold $a_k=0$.

Start with score zero and track the potential
$\Phi(s)=M\E[hs]-\min_k B_k(s)$. It starts at zero. Averaging the
two fallback signs gives $\E[h\,\sgn(s)\one_{\{|s|>i\}}]\le r_0$.
Summing for $0\le i<k+M$ and bounding the excess pointwise gives
\[
 \E[hs]\le (k+M)r_0+\E u_{k+M}(s).
\]
Since $U_k\ge M u_{k+M}$, this implies $\Phi(s)\le M^2$.

Use $a_k(s)$ as the conditional mean of $H'$. If some test has gap
larger than $1/M$, orient its difference $d$ so that
$M\E[(h-a_k(s))d]>2$. The factor two comes from writing the
probability of a positive sign as one half plus half its mean.
For $d\in\{-1,0,1\}$,
\[
 U_k(s+d)\le U_k(s)+M a_k(s)d+1 .
\]
Indeed increasing $|s|$ by one activates at most one additional
hinge, and decreasing it by one loses exactly the active hinges.
Evaluate the new cost at the old $k$ before minimizing again.
It follows that $\Phi(s+d)>\Phi(s)+1$. More than $M^2$ such steps
contradict the upper bound. The final conditional mean meets both
requirements. \qed
\end{proof}

\subsection{Chosen-input simulation and the total loss}\label{sec:sim}
We use semi-honest simulation~\cite[Chap.~7]{goldreich} and give
the distinguisher the receiver's answer alongside the tested view.
Each simulator runs both honest algorithms of the amplified random OT
locally on independent fresh tapes. It retains only the simulated
party's view, including its own pads or choice and received bit.
Alice's simulator, given $x_0,x_1$, generates a fair independent request
$d$ and computes her two replies. Bob's simulator, given $c,x_c$, computes
$d=c\xor C$, sets $z_c=x_c\xor Y^*$ and samples $z_{1-c}$ independently
and uniformly. Here the starred bits and $C$ refer to the root. Neither
simulator needs the error or the hidden label as an additional input.

\begin{lemma}[Loss of the computational step]\label{lem:loss}
Fix one side and one test of its view and the joint answer. Let $N$
be the number of independent leaves and fix an integer $M\ge1$.
Suppose each leaf has error at most $0.031$ and the predictors of
Lemma~\ref{lem:replace} for the tests below have advantage at most
$0.072$. Then the decoding error is at most $2^{-\kappa}$
and the distinguishing gap is at most
\begin{equation}\label{eq:gap}
                 \tfrac32\,2^{-\kappa}+N/M .
\end{equation}
\end{lemma}
\begin{proof}
Let $Z_f$ be the root view augmented by its error $E_f$, and $H_f$
the root hidden sign. First change the joint answer to $x_c$ and,
for Bob, set the selected reply to $x_c\xor Y^*$. Both changes are
confined to the same error event. The recurrence on the actual
independent leaves bounds its probability by $2^{-\kappa}$.
After this change the remaining comparison is between the actual
root label and a fresh fair sign. For a suitable Boolean test $D$
the signed difference is
\[
 \tfrac12\E[H_f(D(Z_f,1)-D(Z_f,-1))].
\]
In fact the label sets the request for Alice and the unselected
ciphertext for Bob. Choose the orientation of the difference for a
nonnegative mean. A sign predictor using this difference and a fair
tie coin has correlation twice the absolute gap. Fix the better tie coin.

At a leaf take $V$ to be the tested party's view augmented by $E$
and $H$ its hidden sign. The pair $(V,H)$ determines both parties'
outputs. For Alice it recovers $C$ and $Y^*=X_C^*\xor E$. For Bob
it recovers $X_C^*=Y^*\xor E$ and $X^*_{1-C}$. The amplifier uses
only the outputs of child transfers. Fix the other leaves and all
gate coins as advice. The event that the chosen root predictor succeeds
is now a Boolean test of $(V,H)$ at this leaf. Take all such tests at
all positions for $\mathcal D$. Allow all syntactically well-formed
settings of the other leaves and coins, including view--label pairs
of zero probability in an honest execution.

Apply Lemma~\ref{lem:replace} with $r_0=0.072$ and replace the independent
leaves one at a time. The change in success probability is at most
$N/M$. Each replacement preserves $V$ and thus the error marginal.
It gives the statistical prediction bound for this side, sufficient
for every channel calculation above. It need not realize the other
party's history. The final statistical prediction advantage is at most
$2^{-\kappa}$. Dividing that advantage by two and adding the hybrid
and correctness losses proves~\eqref{eq:gap}. \qed
\end{proof}

For every fixed positive integer $d$, take $M=4\kappa^d N$.
A polynomial terminal test gives polynomial-size single-leaf tests.
A sum of at most $M^2+1$ oriented differences and its threshold
also have polynomial-size circuits. Thus the weak bounds hold
eventually at the required size. We choose the terminal size and $d$
first, then the size of the source tests, then the onset of CDP.
The protocol never uses $d$ or $M$. Equation~\eqref{eq:gap}
is eventually less than $\kappa^{-d}$, proving Theorem~\ref{thm}.

\section{From local executions to finite experiments}\label{sec:formal}
Butler, Aspinall and Gasc\'on~\cite{cryptHOL} proved security of OT
protocols in CryptHOL against semi-honest and malicious adversaries.
General frameworks include FCF in Coq~\cite{fcf} and VCVio in
Lean~\cite{vcvio}. We verify the reduction in Lean~4~\cite{lean4}
and use mathlib~\cite{mathlib} for the Gaussian comparison.

In \texttt{Paper.end\_to\_end}, a source is a family of finite rational
probability kernels with a projection to one view. A terminal test
reads a serialized history and the receiver's answer. The theorem
bounds both error and distinguishing advantage. We apply it to each
of the two projections of the same execution.

\begin{lemma}[Local reconstruction]\label{lem:readout}
For the protocols in Theorem~\ref{thm}, the local views and joint
answer in the real and simulated experiments admit polynomial-size
readouts of the corresponding finite records. One may use a dummy
record on exhaustion of a weak leaf at an additional distinguishing
cost of at most $2N\tau$, where
$\tau=4\kappa(0.88725)^\kappa+(0.66)^\kappa$.
\end{lemma}
\begin{proof}
Pad both source tapes to their polynomial time bounds. For each
input pair use the law of the entire deterministic execution on
these tapes, indexed by a finite set common to all pairs. Its masses
are dyadic. Project to the observer's complete source view and retain
$O$ on the full outcome for the accuracy event. For Bob exchange
the two input slots of the kernel, so the observer's input is always
first. In his projection $O$ is efficiently readable. This realizes
the two neighbor conditions on the same source. The source projection
never gives Alice the other tape or Bob's output as extra data.

A retained local phase record stores the observer's input, source
view, entire mask tape, opposite disclosure, and local passing bit
and offset index. The local disclosure follows from the stored tape.
For offset index $i$ put $u=-w+i\Delta$. The phase message is
$(bP_0+u-D')\bmod L$, where $D'$ is $A'$ for Alice and $B'$ for Bob
and $b$ is the local bit. Thus Bob can recover the incoming message
without the disagreement, and Alice recovers her sampling bits.
The sampler reads the index most significant bit first. The record
uses little-endian binary, so reversing the wires suffices. Negative
rounding ties go to the smaller grid point. The flag is positive.

For a successful leaf, use the log field for the local projections
of all discarded groups and the four final rejection prefixes.
For a rejected phase the raw trial includes Alice's draw and both
grid values can be computed from the raw data. Project to the local
tape, source view, disclosures, phase message and negative flag.
For a discarded group the four retained records also carry the
disagreements in the logging experiment. These suffice to recover
the public parities for Bob. Drop the disagreements after projection.
Store lengths with padding. Insert the four
retained records in order and append Alice's two parity bits and
Bob's positive flag. This reconstructs every local attempt, including
the negative flags. The bounded loops take at most $4\kappa^2$ trials.
If a slot exhausts after other slots have succeeded, the real view
also contains their partial history. For exact recovery, reserve a
tag in the log field for exhaustion. Use the conditional law, given
exhaustion, of the entire padded local history and four fallback
outputs, placing fixed placeholders in the unused record fields.
The fallback kernel can ignore its list argument since the history
already includes every earlier group in the leaf. This matches the
joint leaf law by conditioning on exhaustion and its complement.
The conditional law is finite and rational. On a null event choose
any law. Only the proof uses this conditional distribution.

Alternatively, replace the exhausted log by a dummy and keep the same
fallback outputs. Under the same tapes the records agree unless some
leaf exhausts. A union bound costs $N\tau$ on each side of the
real--ideal comparison. The decoding error is unaffected. The direct
argument of Sect.~\ref{sec:wot} already charges exhaustion with the
whole history present, so it gives~\eqref{eq:gap} without this extra
readout loss.

With $v$ source bits, $t'$ local mask bits and $h$ log bits, the
leaf payload has length $h+4(1+\kappa+2n+v+t')+2$. Each gate records
its local coins, the ordered child records with their exchanges and
the local output pair. The parent messages or choice are among these
local outputs. Read this tree bottom up and append the root messages
and answer.
Every operation has polynomial bit cost, including the exact rounding
comparisons of Sect.~\ref{sec:window}. Extend the decoder to invalid
records by any fixed default. Composing a test of size $b$ with
per-wire readouts of size $c'$ costs at most $b(2c'+1)+c'$ gates
in the formal circuit model. Inputs of the tested party may be fixed
as advice. The same decoder works for the simulator's retained
projection. \qed
\end{proof}

\paragraph{Scope of the formal proof.}
The Lean development proves the Stein comparison, the phase and retry
laws, the discrete replacement lemma, the amplification and the
chosen-input bound. The theorem \texttt{Paper.end\_to\_end\_readout}
composes the result with given readout circuits. Lemma~\ref{lem:readout}
explains on paper how to instantiate the projections and obtain those
circuits for a polynomial-time source. The development does not compile
arbitrary interactive programs or certify a concrete private source.
The executable interpreters evaluate both parties together for testing.
Appendix~\ref{sec:fourier} is independent of the Lean development.

\paragraph{Cost and finite parameters.}
The protocol makes at most $4\kappa^2N$ source calls, with expectation
below $105N$ eventually. In addition to the source, a trial sends two $n$-bit disclosures,
a phase on $18\cdot 2^\kappa$ grid points and one flag. Each gate
uses constantly many bits beyond its children. Thus for a source with
communication $B$ the worst-case communication is
$O(N\kappa^2(B+n+\kappa))$. At $\kappa=128$ the tree alone has
$12^{14}$ leaves. The sufficient numerical condition used for the
formal smoothing bound includes $3/(t n^{1/4})\le 0.00002$, hence
requires $n\ge(150000\cdot2^{30}\Lambda)^4$. This is a limitation of
that estimate. It supplies neither a necessary dimension for OT nor a
starting parameter for computational privacy. Improving the constants
and the cost of amplification are separate questions.

\paragraph{Use of generative AI.}
Generative AI contributed to the technical development of this work.
OpenAI Codex was used to explore a reduction bypassing HMSTY's approximate
erasure channel, develop and revise the Gaussian comparison and security
arguments, construct Lean proofs, write the reference code and prepare
the manuscript. Automated review included requests to check the
neighboring-input argument, conditioning on acceptance, retry logs and
the two simulation directions. These reviews are distinct from kernel
checking of the Lean declarations.

\clearpage
\appendix
\section{A Fourier comparison for the protocol windows}
\label{sec:fourier}
The following proof bypasses the Stein equation for the exact intervals
used in Section~\ref{sec:window}. It shares the single-coordinate CDP
comparison with Lemma~\ref{lem:normal}, so it checks the normal approximation
separately from that privacy argument. Take $L=4.5$, $\omega=2\pi/L$,
and a periodic interval $I$ of length $1/4$ per period. We prove
\[
 \limsup_{\kappa\to\infty}
 \left|\E F(J)\big(\one_{\{Z\in I\}}-\Prb[N\in I]\big)\right|
 <3.5\cdot10^{-5}
\]
uniformly over translations and fixed polynomial test-size bounds.
Reflection handles $-Z$. The normalizing factor $2w$ has not yet been
divided out.

\paragraph{A differential equation.} Let $\mathrm{i}^2=-1$ and
$\phi(s)=\E F(J)\exp(\mathrm{i}sZ)$, for real $s\ge0$.
Write $b_j=X_jY_j\xi_j\eta_j/\sqrt n$, $Z_j=Z-b_j$ and
$M=\sum_j b_j^2$. With $F=F(J)$, use
$e^{-\mathrm{i}s b_j}=1-\mathrm{i}s b_j+r_j$,
$|r_j|\le s^2 b_j^2/2$ to get
\[
 \left|\phi'(s)+s\phi(s)
  -\mathrm{i}\sum_j\E b_j F e^{\mathrm{i}s Z_j}\right|
 \le s\E|M-1|+\frac{s^2}{2}\sum_j\E|b_j|^3
 \le \frac{s+s^2/2}{t\sqrt n}.
\]
The test is held fixed while $s$ varies. The estimate requires no
independence of $F$ from the summands.

\paragraph{A complex score.} On Alice's side fix $X,Y,W_A,S$ and let
$u_j=\E_R[\xi_j F e^{\mathrm{i}sZ_j}]$ and
$v_j=\E_R[\xi_j F e^{\mathrm{i}sZ}]$.
Now $\sum_j|v_j|^2\le1$ by complex Bessel, and on $S_j=+1$ we have
$|u_j-v_j|\le s a/\sqrt n$. Hence
\[
 \sqrt{\E_+|u_j|^2}\le C_s/\sqrt n,\qquad
 C_s=(1-t)^{-1/2}+sa,\qquad |u_j|\le 2\sqrt{t(1-t)}.
\]
In the rare branch, the change $(Y,S)\mapsto(Y^{(j)},S^{(j)})$
preserves both $V$ and $Z_j$ for each fixed tape. Thus the real score
$(|u_j|-b)_+$ satisfies
\[
 \E_-|u_j|\le b+\lambda C_s^2/(4nb)+2\sqrt{t(1-t)}\,\delta
                  +O_\lambda(n^{-2}).
\]
Real and imaginary parts are estimated separately with the same
polynomial-size table method, and taking the modulus is 1-Lipschitz.
The tables may encode any $s$ in a fixed bounded range, with uniform
size and accuracy. Choose $b=\sqrt\lambda C_s/(2\sqrt n)$. Using
$\sqrt{nt(1-t)}(\E_+|u_j|+\E_-|u_j|)$ as before, the sum in the
differential equation is bounded in modulus by
\begin{align*}
 (1+\sqrt\lambda)(\sqrt t+st)+2t\sqrt n\,\delta+o(1)
 &\le A_0+B_0s+o(1),\\
 A_0=2^{-14}+2^{-29},&\qquad B_0=2^{-29}.
\end{align*}
The Bob calculation uses $U$ and omits the $j$th summand in the
same way. All remainders above tend to zero uniformly on each
fixed compact frequency range.

\paragraph{Integrating the bound.} Set
$D(s)=\phi(s)-\phi(0)e^{-s^2/2}$. Since $D(0)=0$, multiply
the differential equation by $e^{s^2/2}$ and integrate. For fixed $s>0$,
\[
 \limsup_\kappa |D(s)|
 \le A_0\int_0^s e^{-(s^2-u^2)/2}\,du+B_0(1-e^{-s^2/2})
 \le 2A_0/s+B_0 .
\]
The last inequality uses $s^2-u^2\ge s(s-u)$ on $[0,s]$.
For negative frequencies take conjugates.

\paragraph{Controlling the entire Fourier series.} Take $r_*=10^{-6}$.
Enlarge $I$ at both ends by $r_*$ for the upper bound, shrink it
by the same amount for the lower bound, and convolve each periodic
indicator with the uniform probability measure on $[-r_*,r_*]$.
These two continuous functions sandwich the indicator, including at
the boundaries. Their Gaussian means differ from the interval
probability by at most $0.8r_*$ each because $\|g\|_\infty<0.4$ and
the one-sided length difference is $2r_*$ for every shift.

For either smoothed indicator and positive integer $k$, the Fourier
coefficient in absolute value is bounded by
\[
 c_k=\min\left\{\frac{1/4+2r_*}{L},\frac{1}{\pi k}\right\}
             \min\{1,1/(\omega k r_*)\}.
\]
This follows by integrating the interval exponential and multiplying
by the sinc factor of the uniform kernel. In particular $\sum_k c_k$
is finite. Since $|D(s)|\le2$ uniformly, truncate the series, take a
limit superior on the finite sum, and then send the cutoff to infinity.
This order avoids any assumption of uniform normal convergence at
unbounded frequencies. The resulting bound on the original test
discrepancy is
\[
 0.8r_*+A_0\frac4\omega\sum_{k\ge1}\frac{c_k}{k}
                    +2B_0\sum_{k\ge1}c_k .
\]
Indeed the zero mode cancels and $0\le F\le1$ permits sandwiching.
With $H_5=1+1/2+\cdots+1/5$ we have
\begin{align*}
 \frac4\omega\sum_{k\ge1}c_k/k
 &\le\frac4\omega\left(\frac{1/4+2r_*}{L}H_5+\frac1{5\pi}\right)<0.546,\\
 2\sum_{k\ge1}c_k
 &\le\frac2\pi\left(1+\log(10^6)+\frac1\omega\right)<10.
\end{align*}
Use $\sum_{k>K}1/k^2\le1/K$ at $K=5$ and $K=10^6$, respectively.
Thus $0.8r_*+0.546 A_0+10B_0<3.5\cdot10^{-5}$.
Substituting this bound into Lemma~\ref{lem:win} gives the independent
upper estimate
\[
   (3.5\cdot10^{-5}+0.4\cdot 2^{-13})/0.25+0.0004+o(1)
       <0.000736+o(1).
\]
This is a second derivation of the required window margin. It makes no
claim about a finite onset for the full-view CDP guarantee.

\urlstyle{same}
\renewcommand{\doi}[1]{\href{https://doi.org/\detokenize{#1}}{doi:\nolinkurl{#1}}}

\end{document}